\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={The sharp inverse Hölder exponent for the averaged sliced Wasserstein distance},
  pdfauthor={Weiming Zhang}
}

\allowdisplaybreaks
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\providecommand{\RR}{\mathbb R} 
\providecommand{\Ball}{B} 
\providecommand{\Prob}{\mathcal P} 
\providecommand{\sphere}{\mathbb S^{d-1}} 
\providecommand{\surf}{\sigma} 
\providecommand{\proj}{P} 
\providecommand{\SW}{\operatorname{SW}} 
\providecommand{\crit}{s} 
\providecommand{\freq}{\lvert\nabla\rvert} 
\providecommand{\astar}{\alpha_*} 

\title[Sharp inverse H\"older exponent for sliced Wasserstein distance]{The sharp inverse H\"older exponent for the averaged sliced Wasserstein distance}
\author{Weiming Zhang}
\date{}

\begin{document}

\begin{abstract}
We determine the best power with which the averaged sliced Wasserstein distance of order $p>1$ controls the ambient Wasserstein distance for arbitrary probabilities on the unit ball in dimension $d\ge2$. The power is $p/(2p+d-2)$ below order two, $2/(d+2)$ from order two through $1+d/2$, and $1/p$ above $1+d/2$. It is attained throughout. We prove the comparison by multiscale coupling below order two and by bounding the full transport cost of order $1+d/2$ by the sliced quadratic distance.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:01-introduction}

One-dimensional projections determine a probability measure. How far apart can two measures be if transporting one projected measure to the other costs little on average? This question arises when multidimensional transport is estimated from its one-dimensional marginals. A coupling on each line is cheap to compute by monotone rearrangement, but the couplings on different lines need not arise from a single coupling in the ambient space.
Rabin, Peyr\'e, Delon and Bernot averaged one-dimensional transport costs over directions to compute sliced barycenters of point clouds~\cite{rabin2012}.

Fix an integer $d\ge2$. Let $\Prob(\Ball_1)$ denote the Borel probability measures on the closed Euclidean unit ball in $\RR^d$. We allow atoms and singular measures. For $1\le q<\infty$, let $W_q$ be the infimum, over couplings, of the $L^q$ norm of the displacement. Take $\surf$ to be probability surface measure on $\sphere$ and write $\mu^\theta$ for the image of $\mu$ under $x\mapsto x\cdot\theta$. The averaged sliced distance is
\[
 \SW_q(\mu,\nu)=
 \left(\int_{\sphere}W_q(\mu^\theta,\nu^\theta)^q\,d\surf(\theta)\right)^{1/q}.
\]
Projecting an ambient coupling gives $\SW_q\le W_q$. On the space of probabilities on $\RR^d$ with finite $q$th moment, Kitagawa and Takatsu showed that $\SW_q$ and $W_q$ induce the same topology and that the ratio $W_q/\SW_q$ is unbounded over distinct pairs when $d\ge2$~\cite{kitagawa2026}.
For fixed $1<p<\infty$, call $\alpha>0$ admissible if the reverse bound $W_p\le C_{d,p,\alpha}\SW_p^\alpha$ holds uniformly on $\Prob(\Ball_1)$. Write $\astar(d,p)$ for the supremum of these exponents and set $\crit=1+d/2$.

Bonnotte established a power comparison on compact supports~\cite[Chapter~5]{bonnotte2013}. At order one, Carlier, Figalli, M\'erigot and Wang proved the endpoint estimate $W_1\le C_d\,\SW_1^{1/d}$ on $\Ball_1$ for every $d\ge2$ by reconstructing a smoothed Lipschitz potential from its projections~\cite[Theorem~2.1]{carlier2025}.
Their compactly supported examples prove sharpness for $d\ge3$~\cite[Section~2.5]{carlier2025}. For the maximum of the projected $W_1$ distances, Bobkov and G\"otze obtained the power $2/(d+2)$ on compact supports~\cite{bobkov2024}. Niles-Weed and Shkrob proved sharpness for that maximum~\cite[Theorem~1.1]{nilesweed2026}.
In dimension two, their unit-disk examples satisfy $W_1\ge\rho$ and $\SW_1\le\max_{\theta}W_1(\mu^\theta,\nu^\theta)\le C\rho^2$ for arbitrarily small $\rho>0$, ruling out every power above $1/2$ for the angular average.
They also gave a lattice example for the average~\cite[Lemma~4.1]{nilesweed2026}. For $p>1$, Letrouit and M\'erigot proved a reverse H\"older estimate for $\SW_p$ under a uniform $q$th moment bound with $q>p$~\cite[Theorem~1.8]{letrouit2026}. Hopper proved that every admissible exponent satisfies $\alpha\le 1/p$~\cite[Section~4.2]{hopper2024}. We show that $1/p$ is admissible precisely when $p\ge\crit$. Park and Slep\v cev related the sliced quadratic distance to a negative Sobolev norm under density and support hypotheses~\cite[Theorem~5.2]{park2025}. For general measures at $p>1$, an estimate on a Lipschitz potential controls the mean displacement, while the cost also depends on how much mass travels a long distance.

Carlier et al.~\cite[Introduction]{carlier2025} identified the case $p>1$ as open. Niles-Weed and Shkrob~\cite[footnote~2]{nilesweed2026} subsequently noted that the optimal powers were unknown for both the angular average and the maximum over directions. The following theorem determines the optimal power for the angular $L^p$ average on the unit ball at every order $1<p<\infty$.
\begin{theorem}\label{thm:introduction-sharp}
For every $d\ge2$ and $1<p<\infty$, the admissible exponents form the interval $(0,\astar(d,p)]$, where
\[
 \astar(d,p)=
 \begin{cases}
 p/(2p+d-2), & 1<p<2,\\
 2/(d+2), & 2\le p\le\crit,\\
 1/p, & p>\crit .
 \end{cases}
\]
\end{theorem}

Theorem~\ref{thm:introduction-sharp} is Theorem~\ref{thm:sharp}, proved in Section~\ref{sec:08-sharpness}. The right endpoint is included even at the two transition orders. In dimension three, for example, the optimal exponents at $p=3/2$, $2$, and $3$ are $3/8$, $2/5$, and $1/3$, respectively.

The estimates for the entire range $p\ge2$ follow from one comparison in which the ambient and projected costs have different orders.
\begin{theorem}\label{thm:introduction-critical}
For every $\mu,\nu\in\Prob(\Ball_1)$,
\[
 W_\crit(\mu,\nu)^\crit\le C_d\,\SW_2(\mu,\nu).
\]
\end{theorem}

Theorem~\ref{thm:introduction-critical} is Theorem~\ref{thm:critical}, proved in Section~\ref{sec:05-critical}. For $2\le p\le\crit$, the critical cost bounds $W_p^\crit$ by monotonicity. For $p>\crit$, the diameter of the support lets the same cost bound $W_p^p$.

Below order two we construct one coupling whose tail at every dyadic scale is bounded by the mass left unmatched after smoothing at that scale. Reconstruction from the projected distribution functions estimates that mass. Interpolation in the direction variable gives the power $2+(d-2)/p$ of the inverse smoothing radius. Integrating the tail of the coupling proves that $p/(2p+d-2)$ is admissible. The planar example in Theorem~\ref{thm:planar-waves} rules out every larger exponent.

At the critical order this scale-by-scale bound produces a logarithm. Given a near-optimal pair of Kantorovich potentials $u,v$, we first raise the upper potential to $v+\varepsilon/2$.
On each ball of the cover we choose a constant between $u$ and $v+\varepsilon/2$ on its intersection with $\Ball_1$. A smooth partition of unity joins these constants into a test $f_\varepsilon$ satisfying $u\le f_\varepsilon\le v+\varepsilon/2$ on $\Ball_1$.
The sizes of the balls control the derivatives of the partition, and the Hardy--Littlewood maximal inequality bounds the fractional derivatives of the resulting test. We reconstruct the smoothed test from one-dimensional functions and expand each at the projection of the source point. The first derivatives have a uniformly bounded angular second moment at every source point. This allows us to integrate against an arbitrary source measure, and the quadratic remainder is controlled by the projected transport cost. Letting $\varepsilon$ tend to zero removes the error in the cost estimate.

The three sharpness examples distinguish the mechanisms behind the three exponents. The first example oscillates in two coordinates. Its projected distribution functions differ mainly at offsets close to zero. When $d>2$, their difference also decays away from directions close to the plane of oscillation. A second construction keeps the displacement small in every projection while the ambient transport still detects oscillation. Finally, moving a small atom between two interior points costs a fixed distance per unit mass in the ambient space. A common spherical component allows that mass to move by much shorter distances in projection.

Section~\ref{sec:02-notation} fixes notation. Section~\ref{sec:03-multiscale} constructs the multiscale coupling and proves the estimate below order two. Sections~\ref{sec:04-calibration} and~\ref{sec:05-critical} construct the smooth test and prove the critical comparison. Sections~\ref{sec:06-planar-waves} and~\ref{sec:07-directional-example} give the two oscillatory examples. Section~\ref{sec:08-sharpness} treats the moving atom and combines the estimates.

\section{Setting and notation}\label{sec:02-notation}

We work in $\RR^d$, $d\ge2$, with Euclidean norm $|\cdot|$.
Write $\Ball_R=\{x:|x|\le R\}$ and let $\Prob(\Ball_R)$ denote the Borel probability measures supported on $\Ball_R$.
Let $\surf$ be probability surface measure on $\sphere$.
For $\theta\in\sphere$ set $\proj_\theta x=x\cdot\theta$ and $\lambda^\theta=(\proj_\theta)_\#\lambda$.
For $1\le q<\infty$ and probabilities on the same Euclidean space we use
\[
 \begin{aligned}
 W_q(\lambda,\tau)&=
 \inf_{\pi\in\Pi(\lambda,\tau)}
 \left(\int |x-y|^q\,d\pi(x,y)\right)^{1/q},\\
 \SW_q(\mu,\nu)&=
 \left(\int_{\sphere}W_q(\mu^\theta,\nu^\theta)^q\,d\surf(\theta)\right)^{1/q}.
 \end{aligned}
\]
Here $\Pi(\lambda,\tau)$ is the set of couplings and the sliced distance is taken in ambient dimension $d$.
We set $\crit=1+d/2$. Constants may depend on fixed dimensions, orders and fixed smoothing functions.

\begin{definition}\label{def:admissibility}
For $1<p<\infty$, an exponent $\alpha>0$ is \emph{admissible} if
$W_p(\mu,\nu)\le C_{d,p,\alpha}\SW_p(\mu,\nu)^\alpha$ uniformly for $\mu,\nu\in\Prob(\Ball_1)$.
We write $\astar(d,p)$ for the supremum of the admissible exponents.
\end{definition}

We use $\widehat f(\xi)=\int e^{-ix\cdot\xi}f(x)\,dx$ and define $\freq^t$ by the multiplier $|\xi|^t$.
For integers $k\ge0$ and $0<\beta\le1$, the norm in $C^{k,\beta}(\RR^d)$ includes the supremum norms of the derivatives through order $k$ and the $\beta$-Hölder seminorms of the derivatives of order $k$.
The notation $A\lesssim B$ means $A\le C B$ with the fixed-parameter dependence of the statement in which it occurs.
\section{Multiscale comparison below order two}\label{sec:03-multiscale}

Fournier and Guillin~\cite[Lemma~5]{fournier2015} bound the transport cost by a weighted sum of mass discrepancies over dyadic partitions. Here we use smooth convolutions to construct one coupling whose displacement tail is controlled at every dyadic scale.
If we smooth $\mu,\nu\in\Prob(\Ball_1)$ by moving each point at most $h$,
the common part of the two densities can be matched using pairs of original
points at distance at most $2h$. We repeat this matching at dyadic
scales and use the projections $\mu^\theta,\nu^\theta$ to estimate the
mass left at each scale. In this section, for $G\in L^1(\RR^d)$ and $h>0$ we write
$G_h(x)=h^{-d}G(x/h)$.

\begin{lemma}\label{lem:multiscale-coupling}
Let $d\ge2$ and put $h_j=2^{-j}$ for integers $j\ge0$. There exists a
radial probability density $K\in C_c^\infty(\RR^d)$ supported in $\Ball_1$
such that for every $\mu,\nu\in\Prob(\Ball_1)$ there is a coupling
$\pi\in\Pi(\mu,\nu)$ satisfying
\[
 \pi\{(x,y):|x-y|>2h_j\}
 \le \tfrac12\|(\mu-\nu)*K_{h_j}\|_{L^1(\RR^d)}
 \qquad\text{for every }j\ge0 .
\]
\end{lemma}

\begin{proof}
We choose $K$ so that one convolution takes us from $h_j$ to $2h_j$.
This lets us match the overlap of the densities at successively coarser
scales. A limit of these finite matchings gives the coupling.

\emph{A convolution identity.}
Fix a radial smooth probability density $\varphi$ supported in $\Ball_1$.
Let $Z_\ell$, $\ell\ge1$, be independent with this density. The series
$Z=\sum_{\ell\ge1}2^{-\ell}Z_\ell$ converges absolutely in $\Ball_1$, and
its law is rotation invariant. It has a smooth density $K$, since it is the
convolution of $\varphi_{1/2}$ with the law of the independent remainder.
The sum $2Z-Z_1$ has the law of $Z$ and is independent of $Z_1$. Dilating
the law of $2Z$ therefore gives
\begin{equation}\label{eq:multiscale-kernels}
 K_{2h}=K_h*\varphi_h \qquad(h>0).
\end{equation}

\emph{The unmatched mass at each scale.}
Fix $J\ge1$. At scale $h_J$ we keep track of the original points $x,y$
as well as the position $z$ after smoothing. The two measures on original
and current positions are $M_z(dx)\,dz$ and $N_z(dy)\,dz$, initially with
\[
 M_z(dx)=K_{h_J}(z-x)\,\mu(dx),\qquad
 N_z(dy)=K_{h_J}(z-y)\,\nu(dy).
\]
At level $j$, let $a(z),b(z)$ be the masses of $M_z,N_z$ and put
$c(z)=\min\{a(z),b(z)\}$. Matching the common mass $c(z)\,dz$ by a
product at each $z$ gives the measure of matched pairs
\[
 \int_{\{c>0\}} c(z)\,
   \frac{M_z}{a(z)}\otimes\frac{N_z}{b(z)}\,dz .
\]
At each $z$ with $c(z)>0$ we remove the fraction $c(z)/a(z)$ of $M_z$
and the fraction $c(z)/b(z)$ of $N_z$. This leaves current densities
$a-c$ and $b-c$. For $j>0$, we convolve both remaining measures in the
$z$ coordinate with $\varphi_{h_j}$ and repeat at level $j-1$.

The subtraction preserves the difference $a-b$. At the finest level this
difference is $(\mu-\nu)*K_{h_J}$, and by \eqref{eq:multiscale-kernels}
each convolution takes $(\mu-\nu)*K_{h_j}$ to $(\mu-\nu)*K_{h_{j-1}}$.
The remaining masses on the two sides are equal and
$(a-c)+(b-c)=|a-b|$. Thus the mass left on either side after matching at
level $j$ is
\[
 m_j=\tfrac12\|(\mu-\nu)*K_{h_j}\|_{L^1(\RR^d)} .
\]
Each original point starts within $h_J$ of its current position. The
convolution at level $j$ adds at most $h_j$ to this distance, so the bound
$h_j$ becomes $2h_j=h_{j-1}$ at the next level. Every pair matched at
level $j$ is therefore at distance at most $2h_j$.

\emph{One coupling for all scales.}
After level zero, if $m_0>0$, we add the product of the remaining
original marginals divided by $m_0$. The resulting measure $\pi_J$ has
marginals $\mu,\nu$, since each match removes exactly its own marginals.
For $0\le j\le J$, the levels $J$ through $j$ have matched a mass $1-m_j$
at distances at most $2h_j$. By compactness of $\Ball_1\times\Ball_1$,
a subsequence of $\pi_J$ converges weakly as $J\to\infty$ to a coupling
$\pi$ with the same marginals. For each fixed $j$, the set
$\{|x-y|>2h_j\}$ is open, so its $\pi$-mass is at most the lower limit of
its masses along the subsequence, hence at most $m_j$.
\end{proof}

\begin{lemma}\label{lem:multiscale-smoothing}
Let $d\ge2$, $1\le q\le2$, and let $K\in C_c^\infty(\RR^d)$ be radial
and supported in $\Ball_1$. Then for all $0<h\le1$ and
$\mu,\nu\in\Prob(\Ball_1)$,
\[
 \|(\mu-\nu)*K_h\|_{L^1(\RR^d)}
 \le C_{d,q,K}\,h^{-2-(d-2)/q}\,\SW_q(\mu,\nu).
\]
\end{lemma}

\begin{proof}
We reconstruct the smoothed density from the distribution functions of
the projections. Integrating the reconstruction kernel in space gives
an angular $L^1$ bound, and Plancherel gives an angular $L^2$ bound.
Splitting the directions between these two estimates gives the power for
intermediate $q$.

\emph{Reconstruction from projected distribution functions.}
Put $\eta=\mu-\nu$. For $\theta\in\sphere$ and $t\in\RR$ set
\[
 F_\theta(t)=\eta\{x:\proj_\theta x\le t\},\qquad
 a(\theta)=\int_\RR |F_\theta(t)|\,dt .
\]
The half-space indicator is jointly Borel in $(\theta,t,x)$, so
$(\theta,t)\mapsto F_\theta(t)$ is measurable. Each $F_\theta$ vanishes
off $[-1,1]$. For any coupling $\gamma\in\Pi(\mu^\theta,\nu^\theta)$,
\[
 a(\theta)\le
 \int_{\RR^2}\int_\RR
 \big|\mathbf 1_{\{u\le t\}}-\mathbf 1_{\{v\le t\}}\big|\,dt\,d\gamma(u,v)
 =\int_{\RR^2}|u-v|\,d\gamma(u,v).
\]
Hölder's inequality and the infimum over $\gamma$ give
$a(\theta)\le W_q(\mu^\theta,\nu^\theta)$. In particular,
$\|a\|_{L^q(\surf)}\le\SW_q(\mu,\nu)$.

Integrating first in $t$ over $[-1,1]$ and using $\eta(\Ball_1)=0$ gives
\[
 ir\widehat F_\theta(r)
 =\int_{\Ball_1}\big(e^{-ir\proj_\theta x}-e^{-ir}\big)\,d\eta(x)
 =\widehat\eta(r\theta).
\]
Write $\kappa(r)=\widehat K(re_1)$ and let
$c_d=|\sphere|/(2\pi)^d$, with $|\sphere|$ the surface area. For a
measurable set $E\subset\sphere$ define
\[
 U_E(x)=c_d\int_E\int_0^\infty
 e^{ir\proj_\theta x}\,i r^d\kappa(hr)\widehat F_\theta(r)\,dr\,d\surf(\theta).
\]
The integral converges absolutely since $|\widehat F_\theta|\le a(\theta)$
and $\kappa$ is rapidly decreasing. Radiality of $\widehat K$ and Fourier
inversion in polar coordinates give $U_{\sphere}=\eta*K_h$. Its support
lies in $\Ball_{1+h}\subset\Ball_2$.

\emph{Two estimates on a set of directions.}
We show that
\begin{equation}\label{eq:multiscale-angular-bounds}
 \|U_E\|_{L^1(\Ball_2)}\lesssim
 \min\left\{h^{-d}\int_E a\,d\surf,\,
 h^{-\crit}\left(\int_E a^2\,d\surf\right)^{1/2}\right\}.
\end{equation}
For the first bound put $g(r)=ir^d\kappa(r)$ on $[0,\infty)$ and
$k(w)=\int_0^\infty e^{irw}g(r)\,dr$. The smoothness and rapid decay of
$\kappa$ and its derivatives give $g,g',g''\in L^1(0,\infty)$.
Moreover $g(0)=g'(0)=0$ because $d\ge2$. Two integrations by parts give
$|k(w)|\le |w|^{-2}\|g''\|_1$ for $w\ne0$. Together with
$|k(w)|\le\|g\|_1$ this gives $k\in L^1(\RR)$. Substituting the
Fourier integral for $\widehat F_\theta$ and rescaling in $r$, we obtain
\[
 U_E(x)=c_d h^{-d-1}\int_E\int_\RR
 k\big((\proj_\theta x-t)/h\big)F_\theta(t)\,dt\,d\surf(\theta).
\]
The sections of $\Ball_2$ perpendicular to $\theta$ have uniformly bounded
$(d-1)$-dimensional volume. Hence
$\int_{\Ball_2}|k((\proj_\theta x-t)/h)|\,dx\le C_d h\|k\|_1$
uniformly in $\theta,t$, giving the first bound.

For the second bound, polar coordinates express $U_E$ as the inverse
Fourier transform of $\mathbf 1_E(\theta)\,ir\kappa(hr)\widehat F_\theta(r)$
at frequencies $r\theta$ with $r>0$. Plancherel and
$|\widehat F_\theta|\le a(\theta)$ give
\[
 \|U_E\|_{L^2(\RR^d)}^2
 \lesssim \int_E a^2\,d\surf
            \int_0^\infty r^{d+1}|\kappa(hr)|^2\,dr
 \lesssim h^{-d-2}\int_E a^2\,d\surf .
\]
Cauchy--Schwarz on $\Ball_2$ gives the second bound in
\eqref{eq:multiscale-angular-bounds}.

\emph{The angular $L^q$ estimate.}
Taking $E=\sphere$ gives the assertion for $q=1,2$. For $1<q<2$, write
$A=\|a\|_{L^q(\surf)}$. If $A=0$, the reconstruction integral vanishes.
Otherwise, put $\lambda=A h^{-(d-2)/q}$ and $E=\{\theta:a(\theta)>\lambda\}$.
On $E$ we have $\int_E a\,d\surf\le\lambda^{1-q}A^q$. On its complement
$\int_{E^c}a^2\,d\surf\le\lambda^{2-q}A^q$. Applying the first bound in
\eqref{eq:multiscale-angular-bounds} to $U_E$ and the second to $U_{E^c}$
therefore yields
\[
 \|\eta*K_h\|_1
 \le \|U_E\|_{L^1(\Ball_2)}+\|U_{E^c}\|_{L^1(\Ball_2)}
 \lesssim h^{-d}\lambda^{1-q}A^q+h^{-\crit}\lambda^{1-q/2}A^{q/2}.
\]
Both terms equal $h^{-2-(d-2)/q}A$, and $A\le\SW_q(\mu,\nu)$.
\end{proof}

\begin{theorem}\label{thm:small}
Let $1<p<2$. For all $\mu,\nu\in\Prob(\Ball_1)$,
\[
 W_p(\mu,\nu)\le C_{d,p}\,\SW_p(\mu,\nu)^{p/(2p+d-2)} .
\]
\end{theorem}

\begin{proof}
We integrate the tail of the displacement $|x-y|$ under a single coupling.
Put $D=\SW_p(\mu,\nu)$ and $b=2+(d-2)/p$. For the kernel $K$ and
the coupling $\pi$ of Lemma~\ref{lem:multiscale-coupling}, apply
Lemma~\ref{lem:multiscale-smoothing} with $q=p$ and $h=h_j=2^{-j}$.
Since $K$ is fixed by the dimension, we obtain
\[
 \pi\{|x-y|>2h_j\}\le C_{d,p}D h_j^{-b}\qquad(j\ge0).
\]
For $0<t<2$ choose $j\ge1$ with $2h_j\le t<4h_j$. The tail is decreasing
in $t$ and vanishes for $t\ge2$, so for some $C$ depending only on $d,p$,
\[
 \pi\{|x-y|>t\}\le\min\{1,CDt^{-b}\}\qquad(t>0).
\]
If $D=0$, the coupling is concentrated on the diagonal. For $D>0$ put
$\rho=(CD)^{1/b}$. Since $b\ge2>p$, integration of the tail gives
\[
 \begin{aligned}
 W_p(\mu,\nu)^p
 &\le \int |x-y|^p\,d\pi
 =\int_0^\infty p t^{p-1}\pi\{|x-y|>t\}\,dt\\
 &\le \int_0^\rho p t^{p-1}\,dt
       +\rho^b\int_\rho^\infty p t^{p-b-1}\,dt
 =\frac{b}{b-p}\,\rho^p .
 \end{aligned}
\]
Taking the $p$th root gives the exponent $1/b=p/(2p+d-2)$.
\end{proof}
\section{A smooth test for the transport cost}\label{sec:04-calibration}

For $\mu,\nu\in\Prob(\Ball_1)$, the dual problem for $W_p(\mu,\nu)^p$ gives
two potentials. We construct a single smooth function between them after a
small upward shift of the upper potential. We use the compact-space form of
Kantorovich duality \cite[Theorem~1.3]{villani2003}.

\begin{theorem}[Kantorovich duality]\label{thm:duality}
For a compact metric space $X$, a continuous cost $c:X\times X\to\RR$ and probabilities $\lambda,\tau$ on $X$, the infimum of $\int c\,d\pi$ over $\Pi(\lambda,\tau)$ equals the supremum of $\int u\,d\lambda-\int v\,d\tau$ over continuous $u,v$ on $X$ satisfying $u(x)-v(y)\le c(x,y)$ for all $x,y\in X$.
\end{theorem}

For the power cost, raising $v$ by $\delta>0$ gives $u(a)\le v(b)+\delta$
whenever $|a-b|\le\delta^{1/p}$. Thus a constant fits between $u$ and
$v+\delta$ on the portion of any ball of diameter at most $\delta^{1/p}$
in $\Ball_1$. The potentials may allow a larger radius at a given center.
Our derivative estimate at these varying radii uses the maximal inequality
\cite[Chapter~I, Theorem~1(c)]{stein1970}.

\begin{theorem}[Hardy--Littlewood maximal inequality]\label{thm:maximal}
For $1<q<\infty$, the centered maximal operator of ball averages of the absolute value maps $L^q(\RR^d)$ boundedly into $L^q(\RR^d)$.
\end{theorem}

Write $B(z,r)=\{x:|x-z|<r\}$ for an open ball and $M$ for the centered
maximal operator. Since $M$ takes a supremum over radii, the same norm
bound applies when the radius of each average depends on its center.

\begin{lemma}\label{lem:calibration-fractional}
Let $0<\gamma<2$, let $\rho:\RR^d\to(0,1]$ be $1$-Lipschitz, and let
$G\in C_c^\infty(B(0,3))$. Suppose that for some $A>0$ and every
$z\in\RR^d$,
\[
 |G(z)|\le A\rho(z)^\gamma,\qquad |D^2G(z)|\le A\rho(z)^{\gamma-2}.
\]
Then $\|\freq^\gamma G\|_{L^q(\RR^d)}\le C_{d,\gamma,q} A$ for every
$1<q<\infty$.
\end{lemma}

\begin{proof}
The Hessian controls second differences up to the local radius. At larger
distances we use the size of $G$ and the maximal inequality.

\smallskip\noindent\emph{Second differences at small distances.}
The Fourier multiplier has the integral representation
\[
 \freq^\gamma G(z)=c_{d,\gamma}\int_{\RR^d}
 \frac{2G(z)-G(z+h)-G(z-h)}{|h|^{d+\gamma}}\,dh .
\]
Indeed, the $L^1$ norm in $z$ of the numerator is at most
$\min\{|h|^2\|D^2G\|_1,4\|G\|_1\}$ by Taylor's formula and translation
invariance. This permits Fourier transformation under the integral.
The resulting multiplier before normalization is the integral of
$(2-2\cos(h\cdot\xi))|h|^{-d-\gamma}$ in $h$. This integral is finite for
$0<\gamma<2$ and positive for $|\xi|=1$. Rotation and scaling give its
value at $\xi$ as $c_{d,\gamma}^{-1}|\xi|^\gamma$.

For $|h|\le\rho(z)/2$, the Lipschitz bound gives $\rho\ge\rho(z)/2$
along both segments from $z$ to $z\pm h$. The Hessian bound thus controls
the absolute integral over these $h$ by
\[
 C_d A\rho(z)^{\gamma-2}\int_0^{\rho(z)/2} t^{1-\gamma}\,dt
 \le C_{d,\gamma}A .
\]
This part vanishes for $|z|>4$ since $G$ is supported in $B(0,3)$ and
$\rho\le1$.

\smallskip\noindent\emph{Ball averages at large distances.}
On $|h|>\rho(z)/2$, the contribution from $2G(z)$ is bounded by
$C_{d,\gamma}|G(z)|\rho(z)^{-\gamma}\le C_{d,\gamma}A\mathbf{1}_{\Ball_3}(z)$.
For $y=z\pm h$ we have $\rho(y)\le\rho(z)+|h|\le3|z-y|$.
The two translated terms therefore contribute in absolute value at most
$C_{d,\gamma}A H(z)$, with
\[
 H(z)=\int_{\Ball_3}
 \frac{\rho(y)^\gamma}{(\rho(y)+|z-y|)^{d+\gamma}}\,dy .
\]
Fix $1<q<\infty$, put $q'=q/(q-1)$, and take a nonnegative
$b\in C_c^\infty(\RR^d)$. For fixed $y$ put $r=\rho(y)$. Integrating the
kernel in $H$ against $b(z)\,dz$ over
$B(y,r)$ gives at most $C_d M b(y)$. On $2^j r<|z-y|\le2^{j+1}r$, the
kernel is at most $2^{-j(d+\gamma)}r^{-d}$ and the integral of $b$ is
at most $|B(y,2^{j+1}r)|M b(y)$. Summing over $j\ge0$ and integrating in
$y$ gives
\[
 \int_{\RR^d} H(z)b(z)\,dz
 \le C_{d,\gamma}\int_{\Ball_3} M b(y)\,dy
 \le C_{d,\gamma}|\Ball_3|^{1/q}\|M b\|_{q'}
 \le C_{d,\gamma,q}\|b\|_{q'}
\]
by Theorem~\ref{thm:maximal}. Duality bounds $\|H\|_q$ by the same
constant. Together the two distance ranges give
$|\freq^\gamma G|\le C_{d,\gamma} A(\mathbf{1}_{\Ball_4}+H)$, as required.
\end{proof}

\begin{theorem}\label{thm:calibration}
Let $2\le p<\infty$, $k=\lceil p\rceil-1$ and $\beta=p-k$.
For $\mu,\nu\in\Prob(\Ball_1)$ and $0<\varepsilon<1$, there exists a real $f\in C_c^\infty(\{x:|x|<3\})$ satisfying
\[
 W_p(\mu,\nu)^p-\varepsilon\le\int f\,d(\mu-\nu),
 \qquad \|f\|_{C^{k,\beta}}\le C_{d,p}.
\]
The same $f$ satisfies $\|\freq^p f\|_{L^q(\RR^d)}\le C_{d,p,q}$ for every $1<q<\infty$.
\end{theorem}

At $p=2$, Bo{\l}botowski and Bouchitt\'e~\cite[Theorem~3.1]{bolbotowski2026} proved the related bound $W_2^2\le 4Z_2$ for measures with the same barycenter and finite second moments. The Zolotarev distance $Z_2$ is the supremum of $\int f\,d(\mu-\nu)$ over functions whose gradients are $1$-Lipschitz. At the critical order $p=\crit$, Section~\ref{sec:05-critical} uses both the H\"older and Fourier derivative bounds of Theorem~\ref{thm:calibration} to estimate this pairing for the chosen test function. Letting $\varepsilon$ tend to zero then bounds $W_\crit(\mu,\nu)^\crit$.

\begin{proof}
We find the radii on which a constant can separate the dual potentials.
On overlapping balls we choose constants whose difference is controlled
by the $p$-th power of the radius. This controls the derivatives when we
join the constants with a partition of unity.

\smallskip\noindent\emph{Radii for separating the potentials.}
By Theorem~\ref{thm:duality} for the cost $|a-b|^p$ on $\Ball_1$, choose
a feasible pair $u_0,v_0$ with dual value at least
$W_p(\mu,\nu)^p-\varepsilon/2$. A common translation gives $\min v_0=0$.
Taking $b$ at this minimum in the dual constraint gives $u_0(a)\le2^p$.
Put $u=\max\{u_0,0\}$ and $v=\min\{v_0,2^p\}$. Both take values in
$[0,2^p]$. At any pair $(a,b)$ where a truncation acts, $u(a)\le v(b)$.
Thus the pair is feasible and the truncations can only increase its dual
value. With $w=v+\varepsilon/2$, we have
\begin{equation}\label{eq:calibration-obstacles}
 u(a)-w(b)\le |a-b|^p-\varepsilon/2,\qquad
 \int u\,d\mu-\int w\,d\nu\ge W_p(\mu,\nu)^p-\varepsilon .
\end{equation}

For $z\in\RR^d$ and $r>0$, let $I(z,r)$ be the set of constants in
$[0,2^p]$ lying between $u$ and $w$ throughout $\Ball_1\cap B(z,r)$.
It is nonempty exactly when $u(a)\le w(b)$ for all $a,b$ in this
intersection. Define
\[
 \rho(z)=\sup\{0<r\le1:I(z,r)\ne\varnothing\}.
\]
For $r_0=(\varepsilon/2)^{1/p}/2$, any $a,b\in\Ball_1\cap B(z,r_0)$
satisfy $|a-b|^p\le\varepsilon/2$. By \eqref{eq:calibration-obstacles},
$I(z,r_0)$ is nonempty and $r_0\le\rho(z)\le1$. If $I(z,r)$ is
nonempty and $r>|z-z'|$, then
$B(z',r-|z-z'|)\subset B(z,r)$. Taking suprema over $r\le1$ and
interchanging centers shows that $\rho$ is $1$-Lipschitz.

\smallskip\noindent\emph{Compatible constants on overlapping balls.}
Choose a maximal disjoint family of balls $B(z_i,\rho_i/40)$, where
$\rho_i=\rho(z_i)$. Since $r_0\le\rho_i\le1$, only finitely many of
their centers lie in any bounded set. For each $z$, maximality gives an
$i$ such that $B(z,\rho(z)/40)$ meets $B(z_i,\rho_i/40)$. Then
\[
 40|z-z_i|<\rho(z)+\rho_i\le |z-z_i|+2\rho_i .
\]
Thus the balls $B(z_i,\rho_i/16)$ cover $\RR^d$. The larger balls
$V_i=B(z_i,\rho_i/8)$ have bounded overlap. Indeed, at $z\in V_i$ we
have $7\rho_i/8\le\rho(z)\le9\rho_i/8$. The disjoint balls of radii
$\rho_i/40$ for these indices have volumes bounded below by
$c_d\rho(z)^d$ and all lie in $B(z,2\rho(z))$.

For each $i$, the interval $I_i=I(z_i,\rho_i/4)$ is closed and nonempty
by the definition of $\rho_i$ and the nesting of the intervals. When
$\rho_i=1$, choose any $c_i\in I_i$. When $\rho_i<1$, a radius strictly
between $\rho_i$ and $\min\{2\rho_i,1\}$ has empty interval. We can
therefore choose $a_i,b_i\in\Ball_1\cap B(z_i,2\rho_i)$ with
$A_i=u(a_i)>w(b_i)$. Let $c_i$ be the closest point of $I_i$ to $A_i$.
For $y\in\Ball_1\cap B(z_i,\rho_i/4)$, \eqref{eq:calibration-obstacles}
gives
\[
 u(y)\le w(b_i)+(9\rho_i/4)^p\le A_i+(9\rho_i/4)^p,\qquad
 w(y)\ge A_i-(9\rho_i/4)^p .
\]
Since $A_i\in[0,2^p]$, these bounds give $|c_i-A_i|\le(9\rho_i/4)^p$.

If $V_i$ meets $V_j$, their radii are comparable and
$|z_i-z_j|\le(\rho_i+\rho_j)/8$. When both $\rho_i,\rho_j<1$, we have
$|a_i-b_j|\le C\rho_i$ and hence
\[
 A_i-A_j\le u(a_i)-w(b_j)\le |a_i-b_j|^p\le C_p\rho_i^p .
\]
Interchanging $i,j$ bounds the opposite difference. The estimates for
$|c_i-A_i|$ and $|c_j-A_j|$ then give $|c_i-c_j|\le C_p\rho_i^p$.
If either radius equals one, both are bounded below by $7/9$ and
$c_i,c_j$ lie in $[0,2^p]$. Thus in all cases
\begin{equation}\label{eq:calibration-overlap}
 |c_i-c_j|\le C_p\rho_i^p\qquad\text{whenever }V_i\cap V_j\ne\varnothing .
\end{equation}

\smallskip\noindent\emph{A smooth function between the potentials.}
Fix $0\le\eta\in C_c^\infty(B(0,1/8))$ equal to one on $\Ball_{1/16}$.
Set $\eta_i(z)=\eta((z-z_i)/\rho_i)$ and $\psi_i=\eta_i/\sum_j\eta_j$.
The sum in the denominator is locally finite and at least one. At
$z\in V_i$ only terms with $z\in V_j$ can contribute to its derivatives.
There are at most $C_d$ such terms, with $\rho_j$ comparable to $\rho_i$.
Differentiating the quotient gives
$|\partial^\alpha\psi_i|\le C_{d,\alpha}\rho_i^{-|\alpha|}$.

The function $F=\sum_i c_i\psi_i$ takes values in $[0,2^p]$. At any
$z\in\Ball_1$ with $\psi_i(z)>0$, we have $z\in B(z_i,\rho_i/4)$, so
$u(z)\le c_i\le w(z)$. The same inequalities hold for $F(z)$ since the
weights sum to one. For $|\alpha|\ge1$ and $z\in V_j$, we have
\[
 \partial^\alpha F(z)=
 \sum_{i:\,z\in V_i}(c_i-c_j)\partial^\alpha\psi_i(z).
\]
By \eqref{eq:calibration-overlap} and bounded overlap, this is bounded
in absolute value by $C_{d,p,\alpha}\rho(z)^{p-|\alpha|}$. Choose a
smooth cutoff $0\le\chi\le1$ equal to one on $\Ball_2$ and compactly
supported in $B(0,3)$, and put $f=\chi F$. Where $|z|\ge2$ we have
$\rho(z)=1$ because $B(z,1)$ misses $\Ball_1$. The product rule gives
\begin{equation}\label{eq:calibration-derivatives}
 \|f\|_\infty\le2^p,\qquad
 |\partial^\alpha f(z)|\le C_{d,p,\alpha}\rho(z)^{p-|\alpha|}
 \quad (|\alpha|\ge1).
\end{equation}
On $\Ball_1$ we have $u\le f\le w$, so \eqref{eq:calibration-obstacles}
gives $\int f\,d(\mu-\nu)\ge W_p(\mu,\nu)^p-\varepsilon$.

\smallskip\noindent\emph{H\"older and Fourier bounds.}
Estimate \eqref{eq:calibration-derivatives} bounds the derivatives
through order $k$ in supremum norm. Fix $|\alpha|=k$ and
$t=|z-z'|>0$. If $t<\rho(z)/2$, the radius is at least $\rho(z)/2$ on
the segment, so the order-$(k+1)$ estimate gives
$|\partial^\alpha f(z)-\partial^\alpha f(z')|
\le C_{d,p}t\rho(z)^{\beta-1}\le C_{d,p}t^\beta$.
If $t\ge\rho(z)/2$, then $\rho(z)\le2t$ and $\rho(z')\le3t$. The
order-$k$ estimate at the two endpoints gives the same bound.
This proves the $C^{k,\beta}$ estimate, including $\beta=1$.

For even $p$, the operator $\freq^p=(-\Delta)^{p/2}$ is local.
Its value on $f$ is supported in $\Ball_3$ and bounded by
\eqref{eq:calibration-derivatives} with $|\alpha|=p$, which gives the
$L^q$ estimate. For the remaining orders, write $p=m+\gamma$ with $m$
even and $0<\gamma<2$. Here $m\ge2$. For $G=(-\Delta)^{m/2}f$, the
orders $m$ and $m+2$ in \eqref{eq:calibration-derivatives} give
\[
 |G(z)|\le C_{d,p}\rho(z)^\gamma,\qquad
 |D^2G(z)|\le C_{d,p}\rho(z)^{\gamma-2}.
\]
Since $\freq^p f=\freq^\gamma G$, Lemma~\ref{lem:calibration-fractional}
applied to this fixed $G$ gives the claimed bound for every $1<q<\infty$.
\end{proof}
\section{The critical comparison}\label{sec:05-critical}

We use the Fourier convention of Section~\ref{sec:02-notation} and write
$|\sphere|$ for the surface area of $\sphere$. To bound $W_\crit^\crit$
by $\SW_2$, we write a smooth test as an average of functions of
$\proj_\theta x$ and expand each function at the projected source point.
Differentiating the polar Fourier formula in the projected variable
changes the radial weight from $r^{d-1}$ to $r^d$.

\begin{lemma}\label{lem:critical-angular-derivative}
Let $d\ge2$, let $u$ be a Schwartz function on $\RR^d$, and put
$g=\freq^\crit u$. Then for every $x\in\RR^d$,
\[
 \left(\int_{\sphere}\left|\int_0^\infty
 e^{ir\proj_\theta x}\widehat u(r\theta)r^d\,dr
 \right|^2\,d\surf(\theta)\right)^{1/2}
 \le C_d\bigl(\|g\|_{3/2}+\|g\|_3\bigr).
\]
\end{lemma}

\begin{proof}
Replacing $u$ by $u(\cdot+x)$ accounts for the phase and preserves both
norms of $g$, so we may take $x=0$. Since $\crit+d/2-1=d$, the radial
integrand is $\widehat g(r\theta)r^{d/2-1}$. In the squared modulus of
the integral, write the two radii as $tr$ and $r$. Polar coordinates give
\begin{align*}
 &\int_{\sphere}\left|\int_0^\infty
       \widehat g(r\theta)r^{d/2-1}\,dr\right|^2\,d\surf(\theta)\\
 &\qquad=\frac{1}{|\sphere|}
   \int_0^\infty\left(\int_{\RR^d}
      t^{d/2}\widehat g(t\xi)\overline{\widehat g(\xi)}\,d\xi
   \right)\frac{dt}{t}.
\end{align*}
The change of variables is justified by absolute convergence, since
$\widehat g(\xi)=|\xi|^\crit\widehat u(\xi)$ is bounded near zero and
decays rapidly at infinity. Its weak derivatives of orders $j\le d$
are integrable, being $O_u(|\xi|^{\crit-j})$ near zero. Fourier
inversion then gives $g(z)=O_u((1+|z|)^{-d})$, so both Lebesgue norms
are finite. Set $g_t(z)=t^{-d/2}g(z/t)$ for $t>0$.
By Plancherel the inner integral is
$(2\pi)^d\int_{\RR^d}g_t(z)\overline{g(z)}\,dz$.
We have $\|g_t\|_{3/2}=t^{d/6}\|g\|_{3/2}$ and
$\|g_t\|_3=t^{-d/6}\|g\|_3$. Applying H\"older's inequality in both
orders gives
\[
 \left|\int_{\RR^d}g_t(z)\overline{g(z)}\,dz\right|
 \le \min\{t^{d/6},t^{-d/6}\}\,\|g\|_{3/2}\|g\|_3 .
\]
The minimum is integrable against $dt/t$. Taking square roots and using
the arithmetic--geometric mean inequality proves the bound.
\end{proof}

The point $x$ is fixed across directions in this estimate. We can
therefore integrate its square against the source measure, even when
that measure has atoms.

\begin{proposition}\label{prop:testing}
Put $k=\lceil\crit\rceil-1$ and $\beta=\crit-k$.
For $R>0$, $\mu,\nu\in\Prob(\Ball_1)$ and real $f\in C_c^\infty(\{x:|x|<R\})$,
\[
 \left|\int f\,d(\mu-\nu)\right|
 \le C_{d,R}\SW_2(\mu,\nu)
 \left(\|f\|_{C^{k,\beta}}+\|\freq^\crit f\|_{3/2}+\|\freq^\crit f\|_3\right).
\]
\end{proposition}

\begin{proof}
We smooth the test at scale $h$ and bound the first two derivatives of
its one-dimensional profiles. In the Taylor expansion along a projected
coupling, the first derivative is evaluated at the source and the second
derivative is paired with the squared displacement.

\smallskip\noindent\emph{Approximation to order $h^\crit$.}
Fix a real even $\kappa\in C_c^\infty(\RR)$ equal to one near zero.
Let $\rho$ be the inverse Fourier transform on $\RR^d$ of
$\xi\mapsto\kappa(|\xi|)$. For $0<h\le1$ set
$\rho_h(z)=h^{-d}\rho(z/h)$ and $f_h=\rho_h*f$. The Schwartz function
$\rho$ has integral one, and all its moments of positive order vanish
because its Fourier transform is constant near zero. Taylor expansion
of $f(x-hz)$ to order $k$ thus gives
\begin{equation}\label{eq:critical-approximation}
 \|f-f_h\|_\infty
 \le C_d h^\crit\|f\|_{C^{k,\beta}}
      \int_{\RR^d}|z|^\crit|\rho(z)|\,dz .
\end{equation}

\smallskip\noindent\emph{First derivatives at a fixed source point.}
For $\theta\in\sphere$ and $t\in\RR$, define
\[
 B_\theta(t)=\frac{|\sphere|}{(2\pi)^d}
 \int_0^\infty e^{irt}\kappa(hr)\widehat f(r\theta)r^{d-1}\,dr .
\]
Fourier inversion gives
$f_h(x)=\int_\sphere B_\theta(\proj_\theta x)\,d\surf(\theta)$.
Differentiation in $t$ inserts the factor $ir$. We apply
Lemma~\ref{lem:critical-angular-derivative} to $f_h$ and use
$\freq^\crit f_h=\rho_h*(\freq^\crit f)$ and
$\|\rho_h\|_1=\|\rho\|_1$. With $g=\freq^\crit f$ this yields
\begin{equation}\label{eq:critical-first-derivative}
 \sup_{x\in\RR^d}
 \left(\int_\sphere |B_\theta'(\proj_\theta x)|^2\,d\surf(\theta)\right)^{1/2}
 \le C_d\bigl(\|g\|_{3/2}+\|g\|_3\bigr).
\end{equation}

\smallskip\noindent\emph{Uniform control of the second derivatives.}
Let $U_\theta(t)=\int_{\theta^\perp}f(t\theta+z)\,dz$, with Lebesgue
measure on $\theta^\perp$. Fubini gives
$\widehat U_\theta(r)=\widehat f(r\theta)$. Differentiating $k$ times
under the integral yields
$\|U_\theta^{(k)}\|_\infty\le C_{d,R}\|f\|_{C^{k,\beta}}$, since the
integrand is supported where $|z|\le R$. Put
$m=d+1-k=\lfloor\crit\rfloor$, so $2\le m\le\crit$.
The multiplier taking $U_\theta^{(k)}$ to $B_\theta''$ is a dimensional
constant times $\mathbf{1}_{(0,\infty)}(r)r^m\kappa(hr)$, as
$\widehat{U_\theta^{(k)}}(r)=(ir)^k\widehat f(r\theta)$.
At $h=1$ this compactly supported multiplier has an integrable second
weak derivative, since its value and first derivative vanish at zero
from the right.
Two integrations by parts give an inverse transform bounded by
$C_d(1+|t|)^{-2}$. Dilation then bounds the $L^1$ norm of the kernel
at scale $h$ by $C_d h^{-m}$. Convolution with $U_\theta^{(k)}$ gives
\begin{equation}\label{eq:critical-second-derivative}
 \sup_{\theta,t}|B_\theta''(t)|
 \le C_{d,R}h^{-\crit}\|f\|_{C^{k,\beta}} .
\end{equation}

\smallskip\noindent\emph{The estimate along projected couplings.}
Write $S=\SW_2(\mu,\nu)$ and set
$A(\theta)=(\int |B_\theta'(t)|^2\,d\mu^\theta(t))^{1/2}$.
For each coupling of $\mu^\theta$ and $\nu^\theta$, expand
$B_\theta(v)-B_\theta(t)$ at the source coordinate $t$. The remainder
is bounded in modulus by $\tfrac12\|B_\theta''\|_\infty|v-t|^2$.
Cauchy--Schwarz bounds the integrated linear term by $A(\theta)$ times
the square root of the coupling's quadratic cost. Taking the infimum
over couplings at this fixed $\theta$ gives
\[
 \left|\int B_\theta\,d(\mu^\theta-\nu^\theta)\right|
 \le A(\theta) W_2(\mu^\theta,\nu^\theta)
     +\tfrac12\|B_\theta''\|_\infty W_2(\mu^\theta,\nu^\theta)^2 .
\]
By the source marginal and Fubini,
\[
 \int_\sphere A(\theta)^2\,d\surf(\theta)
 =\int_{\Ball_1}\int_\sphere |B_\theta'(\proj_\theta x)|^2
       \,d\surf(\theta)\,d\mu(x).
\]
Thus angular Cauchy--Schwarz and \eqref{eq:critical-first-derivative}
control the linear term by $C_d S(\|g\|_{3/2}+\|g\|_3)$.
By \eqref{eq:critical-second-derivative} the integrated remainder is
bounded by $C_{d,R}h^{-\crit}\|f\|_{C^{k,\beta}}S^2$.
Integrating the profiles to recover $f_h$ and applying
\eqref{eq:critical-approximation} to both marginals gives
\[
 \left|\int f\,d(\mu-\nu)\right|
 \le C_{d,R}\left[
 (h^\crit+h^{-\crit}S^2)\|f\|_{C^{k,\beta}}
 +S\bigl(\|g\|_{3/2}+\|g\|_3\bigr)\right].
\]
For $0<S\le1$, choose $h=S^{1/\crit}$ so both errors have order $S$.
If $S=0$, let $h$ decrease to zero. For $S>1$ the left-hand side is at
most $2\|f\|_\infty\le 2S\|f\|_{C^{k,\beta}}$.
\end{proof}

\begin{theorem}\label{thm:critical}
For every $\mu,\nu\in\Prob(\Ball_1)$,
\[
 W_\crit(\mu,\nu)^\crit\le C_d\,\SW_2(\mu,\nu).
\]
\end{theorem}

In dimension two this bounds the full quadratic cost by the root mean
square of the projected Wasserstein distances.

\begin{proof}
Since $\crit\ge2$, Theorem~\ref{thm:calibration} applies at $p=\crit$.
For each $0<\varepsilon<1$ its test $f$ has support in $\{x:|x|<3\}$.
The H\"older bound and the two bounds with $q=3/2$ and $q=3$ hold for
this same $f$, with constants depending only on $d$. Taking $R=3$ in
Proposition~\ref{prop:testing} gives
\[
 W_\crit(\mu,\nu)^\crit-\varepsilon
 \le \int f\,d(\mu-\nu)
 \le C_d\,\SW_2(\mu,\nu).
\]
Letting $\varepsilon$ decrease to zero proves the comparison.
\end{proof}
\section{Oscillation in a two-dimensional plane}\label{sec:06-planar-waves}

We write $x=(y,z)\in\RR^2\times\RR^{d-2}$ and decompose each projection
direction as $\theta=(\theta_\parallel,\theta_\perp)$ in the same coordinates.
For $d=2$ we give $\RR^0=\{0\}$ mass one. We construct two measures whose
densities differ by an angular oscillation in $y$. The difference of
their distribution functions after projection by $\proj_\theta$ is the
signed mass of a half-space with normal $\theta$.

\begin{lemma}\label{lem:planar-waves-half-spaces}
Let $d\ge2$, let $a\in C_c^\infty((1/16,1/8))$ be nonnegative and nonzero,
and let $b$ be a smooth radial probability density supported in
$\{z\in\RR^{d-2}:|z|<1/8\}$. Extend $a$ by zero. For each positive integer $n$, set
$g_n(y)=a(r)\cos(n\phi)$ for $y=r(\cos\phi,\sin\phi)\ne0$, set $g_n(0)=0$,
and put
\[
 G_n(x)=g_n(y)b(z),\qquad
 D_{n,\theta}(t)=\int_{\{\proj_\theta x\le t\}}G_n(x)\,dx
 \quad(\theta\in\sphere,\ t\in\RR).
\]
Then for every integer $K\ge1$ there is a constant $C_K$ depending only on
$d,K,a,b$ such that, for every integer $n\ge K+2$ and $h=1/n$,
\[
 |D_{n,\theta}(t)|
 \le C_K h\left(1+\frac{|t|+|\theta_\perp|}{h}\right)^{-K}
 \qquad(\theta\in\sphere,\ t\in\RR).
\]
\end{lemma}

For fixed $c>0$, a half-space carrying signed mass of absolute value at
least $ch$ must have its boundary within $O_c(h)$ of the origin and its
normal within $O_c(h)$ of the plane.

\begin{proof}
We first estimate the half-plane integral by integration by parts. Its
vanishing moments then give the decay in the transverse direction.

\emph{Cancellation in the plane.}
For $e\in\mathbb S^1$ let $H_e(t)=\int_{\{y\cdot e\le t\}}g_n(y)\,dy$.
For every integer $L\ge0$ we claim that
\begin{equation}\label{eq:planar-waves-primitive}
 |H_e(t)|\le C_L h(1+|t|/h)^{-L},\qquad
 \int_\RR t^j H_e(t)\,dt=0 \quad (j=0,\ldots,n-2).
\end{equation}
Let $R(y_1,y_2)=(-y_2,y_1)$. Since $(Ry)\cdot\nabla=\partial_\phi$, the
vector field $h a(r)(Ry)\sin(n\phi)$ has divergence $g_n$. Its flux
across the line $y=te+wRe$ gives
\[
 H_e(t)=-h\int_\RR w\,a\bigl(\sqrt{t^2+w^2}\bigr)
                     \sin\bigl(n\phi(te+wRe)\bigr)\,dw .
\]
The amplitude has bounded integral in absolute value, uniformly in $t$,
so $|H_e(t)|\le C h$. For $t\ne0$, the phase on the line satisfies
$(t^2+w^2)\partial_w\exp(in\phi)=i n t\,\exp(in\phi)$.
Integrating by parts $L$ times gains $(n|t|)^{-L}$ in absolute value.
Each integration replaces the amplitude $A$ by
$\partial_w((t^2+w^2)A)$ up to a constant factor. These amplitudes are
smooth on a fixed compact annulus in $(t,w)$, so their $L^1(dw)$ norms
are bounded uniformly in $t$. This proves the first bound
in~\eqref{eq:planar-waves-primitive}.

The angular integral of $g_n$ vanishes, so $H_e$ has compact support.
Its derivative is $\int_\RR g_n(te+wRe)\,dw$. Integration by parts gives
\[
 \int_\RR t^j H_e(t)\,dt
 =-\frac{1}{j+1}\int_{\RR^2}(e\cdot y)^{j+1}g_n(y)\,dy .
\]
At fixed $r$, the power $(e\cdot y)^{j+1}$ is a trigonometric polynomial
in $\phi$ of degree at most $j+1$. For $j+1<n$ its integral against
$\cos(n\phi)$ is zero, proving the moment identities.

\emph{Decay away from the plane.}
Put $u=|\theta_\parallel|$ and $v=|\theta_\perp|$. If $u=0$, integration
in $y$ gives $D_{n,\theta}=0$. If $v=0$, then
$D_{n,\theta}=H_{\theta_\parallel}$ and~\eqref{eq:planar-waves-primitive}
gives the claim. For $uv>0$ put $e=\theta_\parallel/u$ and
$J(t)=H_e(t/u)$. The density $\kappa$ of the projection of $b(z)\,dz$
along $\theta_\perp/v$ is independent of this unit direction by radiality.
Integration of $b$ over the perpendicular hyperplanes gives a smooth
density supported in $[-1/8,1/8]$. In transverse dimension one it is
$b$ itself. Integrating first in $y$ now gives
\[
 D_{n,\theta}=J*\kappa_v,\qquad \kappa_v(t)=v^{-1}\kappa(t/v).
\]
In particular $|D_{n,\theta}|\le C h$, since $\kappa_v$ has mass one.

Expand $\kappa_v(t-w)$ in $w$ at zero through degree $K-1$. By dilation,
the moment identities in~\eqref{eq:planar-waves-primitive} cancel every
polynomial term against $J(w)\,dw$. The Taylor remainder and the bound
in~\eqref{eq:planar-waves-primitive} with $L=K+2$ give
\[
 |D_{n,\theta}(t)|
 \le C_K v^{-K-1}\int_\RR |w|^K |J(w)|\,dw
 \le C_K h\left(\frac{uh}{v}\right)^{K+1}.
\]
Here $\|\kappa_v^{(K)}\|_\infty=v^{-K-1}\|\kappa^{(K)}\|_\infty$,
and the last integral is estimated by scaling $w$ by $uh$.
Together with $|D_{n,\theta}|\le C h$ and $u\le1$, this gives
$|D_{n,\theta}|\le C_K h(1+v/h)^{-K}$. This suffices when $|t|<v/4$.
When $|t|\ge v/4$, every $w$ in the support of $\kappa_v$ satisfies
$|t-w|\ge |t|/2$. The convolution and~\eqref{eq:planar-waves-primitive}
then give $|D_{n,\theta}(t)|\le C_K h(1+|t|/h)^{-K}$. In this range
$|t|+v\le5|t|$, which proves the asserted joint bound.
\end{proof}

\begin{theorem}\label{thm:planar-waves}
Let $1<p<\infty$. For all sufficiently large integers $n$ there exist absolutely continuous $\mu_n,\nu_n\in\Prob(\Ball_1)$ such that
\[
 W_1(\mu_n,\nu_n)\ge c_{d,p}\,n^{-1},
 \qquad \SW_p(\mu_n,\nu_n)\le C_{d,p}\,n^{-2-(d-2)/p}.
\]
\end{theorem}

The projected $W_p$ is $O(n^{-2})$ in every direction. Its decay away
from the plane gives the additional factor $n^{-(d-2)/p}$ upon averaging.

\begin{proof}
We add the angular oscillation to a common radial density and test it
with a Lipschitz function. On each projected line we use the common
density to bound the cost of a quantile coupling, then average this
bound over the sphere.

\emph{Construction and ambient lower bound.}
Fix $a,b$ as in Lemma~\ref{lem:planar-waves-half-spaces}, depending only
on $d$, and use its functions $g_n,G_n,D_{n,\theta}$. Put $h=1/n\le1/8$.
The functions $G_n$ are uniformly bounded, are supported in $\Ball_{1/4}$,
and have integral zero by angular integration. Let $U=\mathbf 1_{\Ball_1}/|\Ball_1|$
be the uniform probability density on the ball. With $Z_h$ the normalizing
integral, define the probability density
\[
 Q_h(x)=\frac{h\,\mathbf 1_{\Ball_1}(x)}{Z_h(h+|x|)^{d+1}} .
\]
Scaling $x$ by $h$ gives $Z_h\le\int_{\RR^d}(1+|x|)^{-d-1}\,dx$.
Fix $\delta>0$ small enough that $\delta |G_n|\le U/4$ for all $n$.
Take $\mu_n,\nu_n$ with respective densities $(U+Q_h)/2+\delta G_n$
and $(U+Q_h)/2-\delta G_n$. Each integrates to one and dominates
$U/4+Q_h/2$ on the ball.

The function $f_n(y,z)=h g_n(y)$ has Lipschitz constant at most
$h\|a'\|_\infty+\sup_{r>0}|a(r)|/r$, by differentiating in the radial
and unit angular directions. Since $\int_0^{2\pi}\cos^2(n\phi)\,d\phi=\pi$,
\[
 \int f_n\,d(\mu_n-\nu_n)=2\delta\pi h\int_0^\infty a(r)^2 r\,dr .
\]
For every coupling the left-hand side is bounded by the Lipschitz
constant times the mean displacement. Taking the infimum gives
$W_1(\mu_n,\nu_n)\ge c_d h$.

\emph{Transport on a projected line.}
Fix $\theta\in\sphere$, write $v=|\theta_\perp|$, and let $q_h^\theta$
be the density of the projection of $Q_h(x)\,dx$. For $|t|\le1/4$,
integrate on $t\theta+\theta^\perp$ over the disk $|w|\le h+|t|$ in
$\theta^\perp$. There $t\theta+w\in\Ball_1$ and
$h+|t\theta+w|\le2(h+|t|)$. The disk has $(d-1)$-dimensional volume
proportional to $(h+|t|)^{d-1}$, so the upper bound on $Z_h$ gives
\begin{equation}\label{eq:planar-waves-projected-density}
 q_h^\theta(t)\ge c_d\,\frac{h}{(h+|t|)^2}\qquad (|t|\le1/4).
\end{equation}

Let $F_0,F_1$ be the distribution functions of $\mu_n^\theta,\nu_n^\theta$,
respectively. Their densities are positive on $(-1,1)$ by the projected
$U/4$ lower bound. They are continuous there by dominated convergence
in the hyperplane integral, since the boundary of each ball cross-section
has measure zero in $\theta^\perp$. For $0\le\ell\le1$ put
$F_\ell=(1-\ell)F_0+\ell F_1$ and $\rho_\ell=F_\ell'$. Each $\rho_\ell$
dominates $q_h^\theta/2$. For $0<\gamma<1$, the quantile
$X_\ell(\gamma)=F_\ell^{-1}(\gamma)$ satisfies
\[
 \partial_\ell X_\ell(\gamma)
 =\frac{(F_0-F_1)(X_\ell(\gamma))}{\rho_\ell(X_\ell(\gamma))}
\]
by implicit differentiation. Taking $\gamma$ uniform on $(0,1)$ couples
$X_0(\gamma)$ to $X_1(\gamma)$. Jensen's inequality in $\ell$ and the
change of variables $\gamma=F_\ell(t)$ give
\[
 W_p(\mu_n^\theta,\nu_n^\theta)^p
 \le\int_0^1\int_{-1}^1 |F_0(t)-F_1(t)|^p
                            \rho_\ell(t)^{1-p}\,dt\,d\ell .
\]

The difference $F_0-F_1=2\delta D_{n,\theta}$ vanishes for $|t|>1/4$.
Put $m=d-2$, take $K=\lceil 2+m/p\rceil$, and suppose $n\ge K+2$.
Lemma~\ref{lem:planar-waves-half-spaces} controls the numerator, and
\eqref{eq:planar-waves-projected-density} bounds the density from below.
We obtain
\begin{align}
 W_p(\mu_n^\theta,\nu_n^\theta)^p
 &\le C_{d,p} h^{2p-1}\int_{-1/4}^{1/4}
       \frac{(1+|t|/h)^{2p-2}}{(1+(|t|+v)/h)^{Kp}}\,dt \notag\\
 &\le C_{d,p} h^{2p}(1+v/h)^{-m-1}.
 \label{eq:planar-waves-line-cost}
\end{align}
For the last inequality the integrand is bounded by
$(1+(v+|t|)/h)^{-m-2}$, whose integral over $\RR$ is
$2h(1+v/h)^{-m-1}/(m+1)$.

\emph{The angular average.}
For $m>0$, the transverse component of $\theta$ under $\surf$ is uniform
on the unit ball of $\RR^m$. To see this, parametrize the sphere up to a
set of surface measure zero by
\[
 \theta=\bigl(\sqrt{1-|z|^2}(\cos\psi,\sin\psi),z\bigr),
 \qquad |z|<1,\quad 0\le\psi<2\pi .
\]
The $\psi$ derivative has squared length $1-|z|^2$ and is orthogonal
to the $z$ derivatives. The Gram matrix of the $z$ derivatives is
$I+zz^\top/(1-|z|^2)$ with determinant $(1-|z|^2)^{-1}$, so the
surface element is $d\psi\,dz$. It follows by scaling $z$ that
\[
 \int_{\sphere}(1+|\theta_\perp|/h)^{-m-1}\,d\surf(\theta)
 \le C_d h^m\int_{\RR^m}(1+|z|)^{-m-1}\,dz
 \le C_d' h^m .
\]
For $m=0$ we have $v=0$ in every direction, and the angular integral is
$1=h^m$. Thus the line estimate~\eqref{eq:planar-waves-line-cost} and
the angular integral give $\SW_p(\mu_n,\nu_n)^p\le C_{d,p} h^{2p+m}$.
Taking the $p$-th root and using the ambient lower bound $c_d h$ with
$h=1/n$ proves the theorem.
\end{proof}
\section{An example with small displacements in every projection}\label{sec:07-directional-example}

The mass of the half-space $\{\proj_\theta x\le t\}$ is the value of the
projected distribution function at $t$. We construct a perturbation whose
half-space integrals concentrate on the scale $|t|\lesssim h$, uniformly
in $\theta$. A common radial density supplies enough mass at these offsets
to keep the projected quantiles within distance $O(h^\crit)$.

\begin{lemma}\label{lem:directional-example-perturbation}
Let $d\ge2$. There are constants $c_d,C_d,h_d>0$ such that, for every
$0<h<h_d$, there is a real $g_h\in C_c^\infty(\RR^d)$ supported in
$\Ball_{1/8}$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item The integral of $g_h$ is zero and
\[
 \int_{\RR^d}g_h^2\,dx\ge c_d,\qquad
 \|g_h\|_\infty+h\|\nabla g_h\|_\infty\le C_d .
\]
\item For every $\theta\in\sphere$ and $t\in\RR$,
\[
 \left|\int_{\{\proj_\theta x\le t\}}g_h(x)\,dx\right|
 \le C_d h^{d/2}(1+|t|/h)^{-2}.
\]
\end{enumerate}
\end{lemma}

Thus $h g_h$ has Lipschitz constant at most $C_d$, and its integral
against $g_h\,dx$ is at least $c_d h$.

\begin{proof}
We prescribe a Fourier phase constant along rays and fix the $L^2$ mass
of the resulting function. Angular oscillation bounds its amplitude in
space, and restriction of the Fourier transform to each ray controls its
half-space integrals. Spatial decay then allows us to cut off the function.

\emph{Fixed $L^2$ mass.}
Fix nonzero real bumps $a_0\in C_c^\infty((1,2))$ and
$a_j\in C_c^\infty((-1,1))$ for $1\le j<d$. For $\eta_d>0$, put
$r=\eta_d$ and $v_j=\eta_j/r$. For a parameter $\kappa>0$ set
\[
 a(\eta)=a_0(r)\prod_{j=1}^{d-1}a_j(v_j),\qquad
 \psi(\eta)=\kappa\left(v_1+\sum_{j=2}^{d-1}v_j^2\right).
\]
The support of $a$ is compact in $\{\eta_d>0\}$, so we may fix $\kappa>0$
small enough that $|\nabla\psi|\le1/32$ on a neighborhood of this support.
We extend products with $a$ by zero to $\{\eta_d\le0\}$. For $0<h<1/16$
put
\[
 U_h(x)=(2\pi)^{-d}h^{-d/2}\int_{\RR^d}
       a(\eta)e^{i(x\cdot\eta+\psi(\eta))/h}\,d\eta,\qquad
 f_h=2\operatorname{Re}U_h .
\]
Fourier inversion gives
$\widehat U_h(\xi)=h^{d/2}a(h\xi)e^{i\psi(h\xi)/h}$.
This smooth compactly supported transform and its reflected conjugate have
disjoint supports away from zero. Thus $f_h$ is a real Schwartz function
of integral zero. By Plancherel and the change of variables $\eta=h\xi$,
\[
 \int_{\RR^d} f_h^2\,dx=2(2\pi)^{-d}\int_{\RR^d}|a(\eta)|^2\,d\eta
 =:L>0 .
\]

\emph{Uniform size and gradient bounds.}
In the coordinates $(r,v)$ the Jacobian is $r^{d-1}$ and the phase
$x\cdot\eta+\psi(\eta)$ is
\[
 r x_d+(r x_1+\kappa)v_1
       +\sum_{j=2}^{d-1}(\kappa v_j^2+r x_jv_j).
\]
For the $v_1$ integral, the $L^1$ bound for $a_1$ and two integrations
by parts give the majorant $C(1+|r x_1+\kappa|/h)^{-2}$.
Its integral over $1\le r\le2$ is $O(h)$ uniformly in $x_1$. Indeed,
$|r x_1+\kappa|\ge\kappa/2$ when $|x_1|\le\kappa/4$. When
$|x_1|>\kappa/4$, the change of variable to $(r x_1+\kappa)/h$ bounds
the integral by $C h/|x_1|$.

For $2\le j<d$, the derivative of the quadratic phase in $v_j$ is
$2\kappa(v_j-v_*)$, where $v_*=-r x_j/(2\kappa)$. The portion
$|v_j-v_*|\le\sqrt h$ contributes at most $2\sqrt h\|a_j\|_\infty$.
On the complement, integration by parts bounds the boundary terms and the
remaining integral together by
\[
 C_\kappa h\left(\frac{\|a_j\|_\infty+\|a_j'\|_1}{\sqrt h}
       +\|a_j\|_\infty\int_{|w|>\sqrt h}\frac{dw}{w^2}\right)
 \lesssim\sqrt h .
\]
The weight $r^{d-1}a_0(r)$ is bounded. The factor $h$ from integration
in $r$ and the $d-2$ factors $\sqrt h$ cancel the prefactor $h^{-d/2}$
in $U_h$, giving $\|U_h\|_\infty\lesssim1$.
For $d=2$ only the integrations in $v_1$ and $r$ occur. Differentiation
by $h\partial_{x_\ell}$ inserts the factor $i\eta_\ell$. This multiplies
the $r$ weight by $ir$ and, for $\ell<d$, the bump $a_\ell(v_\ell)$ by
$v_\ell$. The same bounds give
\[
 \|f_h\|_\infty+h\|\nabla f_h\|_\infty\lesssim1 .
\]

\emph{Half-space integrals.}
For an integrable function $b$ write
$F_b^\theta(t)=\int_{\{\proj_\theta x\le t\}} b(x)\,dx$.
By Fubini, the Fourier transform of
$t\mapsto\int_{\theta^\perp}U_h(t\theta+y)\,dy$ is
$\tau\mapsto\widehat U_h(\tau\theta)$. This transform vanishes near
$\tau=0$. The inverse transform of $\widehat U_h(\tau\theta)/(i\tau)$
has the projected density as derivative and tends to zero at $-\infty$,
so it equals $F_{U_h}^\theta$. Setting $z=h\tau$ gives
\[
 F_{U_h}^\theta(t)=\frac{h^{d/2}}{2\pi}
    \int_{\RR} e^{izt/h} e^{i\psi(z\theta)/h}
                      \frac{a(z\theta)}{iz}\,dz .
\]
On each half-line meeting the support of $a(z\theta)$, the ratios
$\eta_j/\eta_d$ at $\eta=z\theta$ are constant in $z$. Thus the phase
factor $e^{i\psi(z\theta)/h}$ is constant there. The amplitude
$a(z\theta)/z$ is supported where $1\le |z|\le 2\sqrt d$, and its
derivatives through order two are uniformly bounded since $|\theta|=1$.
For $|t|\le h$ we bound the integral absolutely. For $|t|>h$ we integrate
twice by parts in $z$, gaining $(h/|t|)^2$. Taking twice the real part gives
\[
 |F_{f_h}^\theta(t)|\lesssim h^{d/2}(1+|t|/h)^{-2}.
\]

\emph{Localization in $\Ball_{1/8}$.}
For $|x|\ge1/16$ the phase $\Phi_x(\eta)=x\cdot\eta+\psi(\eta)$
satisfies $|\nabla_\eta\Phi_x|\ge |x|-1/32\gtrsim 1+|x|$ near the
support of $a$. Put $V_x=\nabla_\eta\Phi_x/|\nabla_\eta\Phi_x|^2$.
The operator $(h/i)V_x\cdot\nabla_\eta$ fixes $e^{i\Phi_x/h}$.
The derivatives of $\psi$ are bounded on this support, so $V_x$ and
each fixed order of its $\eta$-derivatives are $O((1+|x|)^{-1})$ there.
Integrating by parts $d+2$ times gives
\[
 |f_h(x)|\lesssim h^{d/2+2}(1+|x|)^{-d-2}\qquad (|x|\ge1/16).
\]
Choose a smooth cutoff $0\le\chi\le1$ supported in $\Ball_{1/8}$ and
equal to one on $\Ball_{1/16}$. Choose a smooth probability density
$b_0$ supported in $\Ball_{1/8}$. Put
\[
 m_h=\int_{\RR^d}\chi f_h\,dx,\qquad g_h=\chi f_h-m_h b_0 .
\]
Then $\int g_h\,dx=0$, and $\int f_h\,dx=0$ gives
$|m_h|\le\|(1-\chi)f_h\|_1$. The tail estimate yields
\[
 \|g_h-f_h\|_1\le 2\|(1-\chi)f_h\|_1\lesssim h^{d/2+2}.
\]
The product rule gives $\|g_h\|_\infty+h\|\nabla g_h\|_\infty\lesssim 1$.
Consequently
\[
 \left|\int_{\RR^d}g_h^2\,dx-L\right|
 \le (\|g_h\|_\infty+\|f_h\|_\infty)\|g_h-f_h\|_1
 \lesssim h^{d/2+2},
\]
which proves (i) for small $h$. For $|t|\le1/8$ the half-space integrals
change by at most $\|g_h-f_h\|_1$. Since $h+|t|\le1$ on this interval,
$h^{d/2+2}\le h^{d/2}(1+|t|/h)^{-2}$, so the bound for $F_{f_h}^\theta$
also gives (ii) there. For $|t|\ge1/8$ the support and zero integral of
$g_h$ give $F_{g_h}^\theta(t)=0$.
\end{proof}

\begin{theorem}\label{thm:all-directions}
For all sufficiently small $h>0$ there are $\mu_h,\nu_h\in\Prob(\Ball_1)$ with smooth densities such that $W_1(\mu_h,\nu_h)\ge c_d h$. In each direction $\theta$ the marginals $\mu_h^\theta,\nu_h^\theta$ admit a coupling supported on $\{(t,v):|t-v|\le C_d h^\crit\}$.
\end{theorem}

For the same pair the coupling bound gives
$\SW_p(\mu_h,\nu_h)\le C_d h^\crit$ simultaneously for all $1\le p<\infty$.

\begin{proof}
We add opposite copies of the perturbation from
Lemma~\ref{lem:directional-example-perturbation} to a common radial
background. We test the ambient cost against the perturbation and bound
the projected displacements by differentiating the quantiles.

\emph{Mass available in each projection.}
Take $h$ in the range of the lemma with $h<1/16$. Fix a smooth radial
probability density $b$ supported in $\Ball_1$ and positive in its
interior. Let $0\le\zeta\le1$ be a smooth radial cutoff equal to one on
$\Ball_{1/2}$ and supported in $\Ball_{3/4}$. Choose $Z_h$ so that
\[
 k_h(x)=\frac{\zeta(x)}{Z_h}\frac{h}{(h^2+|x|^2)^{(d+1)/2}}
\]
has integral one. After $x=hy$, $Z_h$ is the integral of
$\zeta(hy)(1+|y|^2)^{-(d+1)/2}$. It lies between the integrals of
$(1+|y|^2)^{-(d+1)/2}$ over $\Ball_1$ and over $\RR^d$, both finite
and positive. For $|t|\le1/8$, the disk
$\{t\theta+y:y\in\theta^\perp,\ |y|\le h+|t|\}$ lies in $\Ball_{1/2}$,
and $h^2+|t\theta+y|^2\le2(h+|t|)^2$ on the disk. Its $(d-1)$-dimensional
volume is $c_d(h+|t|)^{d-1}$, so the projected density satisfies
\begin{equation}\label{eq:directional-example-projected-density}
 K_h^\theta(t):=\int_{\theta^\perp} k_h(t\theta+y)\,dy
 \ge c_d\frac{h}{(h+|t|)^2}
 =c_d h^{-1}(1+|t|/h)^{-2}.
\end{equation}

\emph{A Lipschitz test for the ambient cost.}
Let $g_h$ be given by Lemma~\ref{lem:directional-example-perturbation}.
Its uniform supremum bound allows us to fix $\varepsilon>0$ with
$\varepsilon\|g_h\|_\infty\le\frac14\min_{\Ball_{1/8}} b$ for all
these $h$. Define
\[
 d\mu_h=\left(\frac{b+k_h}{2}+\varepsilon g_h\right)dx,\qquad
 d\nu_h=\left(\frac{b+k_h}{2}-\varepsilon g_h\right)dx .
\]
Both densities dominate $b/4+k_h/2$ since $g_h$ is supported in
$\Ball_{1/8}$. They are smooth, are supported in $\Ball_1$, and have
integral one because $\int g_h\,dx=0$. For every $\pi\in\Pi(\mu_h,\nu_h)$,
\[
 2\varepsilon\int_{\RR^d}g_h^2\,dx
 =\int (g_h(x)-g_h(y))\,d\pi(x,y)
 \le\|\nabla g_h\|_\infty\int |x-y|\,d\pi(x,y).
\]
Part (i) of the lemma and the infimum over $\pi$ give
$W_1(\mu_h,\nu_h)\ge c_d h$.

\emph{Displacement of the projected quantiles.}
Fix $\theta\in\sphere$ and let $H_0,H_1$ be the distribution functions
of $\mu_h^\theta,\nu_h^\theta$, respectively. For $0\le\tau\le1$ put
$H_\tau=(1-\tau)H_0+\tau H_1$ and $\rho_\tau=\partial_t H_\tau$.
Integrating the smooth compactly supported densities on the hyperplanes
$\{\proj_\theta x=t\}$ gives smooth projected densities. Each is positive
for $-1<t<1$ because $b(t\theta)>0$ and the ambient densities dominate
$b/4$. Thus $\rho_\tau>0$ on $(-1,1)$, and $H_\tau$ goes from zero to
one on $[-1,1]$. For every $0<u<1$ there is a unique
$Q_\tau(u)\in(-1,1)$ with $H_\tau(Q_\tau(u))=u$.
Implicit differentiation gives
\[
 \partial_\tau Q_\tau(u)
 =\frac{(H_0-H_1)(Q_\tau(u))}{\rho_\tau(Q_\tau(u))}.
\]
The difference $H_0(t)-H_1(t)$ is $2\varepsilon$ times the half-space
integral of $g_h$ and vanishes for $|t|\ge1/8$. For $|t|\le1/8$,
part (ii) of the lemma bounds its modulus by
$C_d h^{d/2}(1+|t|/h)^{-2}$. The density satisfies
$\rho_\tau(t)\ge K_h^\theta(t)/2$. By
\eqref{eq:directional-example-projected-density} the factors
$(1+|t|/h)^{-2}$ cancel in the quotient, giving
$|\partial_\tau Q_\tau(u)|\le C_d h^{1+d/2}=C_d h^\crit$.
Integrating over $\tau$ gives this bound for $|Q_1(u)-Q_0(u)|$.
For $U$ uniform on $(0,1)$ the law of $(Q_0(U),Q_1(U))$ is therefore
a coupling of $\mu_h^\theta,\nu_h^\theta$ supported on the asserted strip.
\end{proof}
\section{The sharp exponent}\label{sec:08-sharpness}

We work on $\Ball_1$ with probability surface measure on the directions.
For $p>\crit$, the sharp restriction on $\astar(d,p)$ comes from moving
a small atom a fixed distance.

\begin{proposition}\label{prop:rare-mass}
Let $1<p<\infty$. Regard $\surf$ as a probability on $\RR^d$ supported on $\sphere$, and put $y=e_1/4$.
For $0<t\le 1/2$ set $\mu_t=(1-t)\surf+t\delta_0$ and $\nu_t=(1-t)\surf+t\delta_y$. Then
\[
 W_p(\mu_t,\nu_t)=t^{1/p}/4,\qquad
 c_{d,p}t\le\SW_p(\mu_t,\nu_t)\le C_d t .
\]
\end{proposition}

In each projection the common surface measure fills the interval between
the two atom locations. This lets us couple the projected laws with every
displacement bounded by $C_d t$.

\begin{proof}
We compute the ambient cost from the target support. For the slices we
construct a coupling for the upper bound and use the projected means for
the lower bound.

\smallskip\noindent\emph{Ambient cost.}
Every target point is at distance at least $1/4$ from the origin, so
every coupling incurs cost at least $t4^{-p}$ for the mass at $0$.
Fixing the common sphere mass and sending $0$ to $y$ attains this cost.

\smallskip\noindent\emph{A displacement bound in each direction.}
Reflection preserves the cost and interchanges the directions $\theta$
and $-\theta$, so we may take $b=\proj_\theta y\ge0$.
By rotation invariance the density of $\surf^\theta$ on $(-1,1)$ is
\[
 f_d(z)=k_d(1-z^2)^{(d-3)/2},
\]
with $k_d$ chosen to give integral one. Indeed, in the parametrization
$(z,\sqrt{1-z^2}\,\omega)$, $\omega\in\mathbb S^{d-2}$, the area factor
in the angular variables is $(1-z^2)^{(d-2)/2}$ and the length factor
in $z$ is $(1-z^2)^{-1/2}$. For $d=2$ the two values of $\omega$ give
the two semicircles. In particular $m_d=\min_{[0,1/4]}f_d>0$.

Put $a=(1-t)m_d$. Since $b\le1/4$, the common projected measure
$(1-t)\surf^\theta$ dominates $\gamma=a\mathbf{1}_{[0,b]}(z)\,dz$.
Couple $(1-t)\surf^\theta-\gamma$ to itself by the identity.
To couple the rest, put $\ell=t/a$ and let $T(u)=\min\{b,\max\{0,u\}\}$.
Push forward $a\,du$ on $[-\ell,b]$ by $u\mapsto(T(u),T(u+\ell))$.
The arguments of $T$ range over $[-\ell,b]$ and $[0,b+\ell]$,
respectively. In both marginals $T$ leaves density $a$ on $[0,b]$.
The excess interval of length $\ell$ gives mass $a\ell=t$ at $0$
in the first marginal and at $b$ in the second. Since $T$ is
$1$-Lipschitz, every displacement in the resulting coupling is at
most $\ell\le 2t/m_d$.

\smallskip\noindent\emph{Two-sided sliced bound.}
For any coupling of the projected laws, the $L^p$ norm of the
displacement is at least the absolute difference $t|\proj_\theta y|$
of their means. Taking the angular $L^p$ norm of this lower bound and
the uniform upper bound gives
\[
 t\left(\int_{\sphere}|\proj_\theta y|^p\,d\surf(\theta)\right)^{1/p}
 \le \SW_p(\mu_t,\nu_t)\le 2t/m_d .
\]
The integral is positive since $|\proj_\theta y|$ is positive in a
neighborhood of $e_1$.
\end{proof}

\begin{theorem}\label{thm:sharp}
For every $d\ge2$ and $1<p<\infty$, the admissible exponents form the interval $(0,\astar(d,p)]$, where
\[
 \astar(d,p)=
 \begin{cases}
 p/(2p+d-2), & 1<p<2,\\
 2/(d+2), & 2\le p\le\crit,\\
 1/p, & p>\crit .
 \end{cases}
\]
\end{theorem}

In dimension two the critical order is $2$, so the formula reads
$\astar(2,p)=1/\max\{2,p\}$.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
We match an endpoint estimate with an example in each range of $p$,
then use bounded support to pass to smaller powers.
Fix $\mu,\nu\in\Prob(\Ball_1)$ for the estimates and let $\alpha$ be any
admissible exponent as in Definition~\ref{def:admissibility}.
For $1\le q\le r<\infty$, H\"older's inequality on each probability
coupling gives $W_q(\mu,\nu)\le W_r(\mu,\nu)$ after taking infima.
The same comparison on each line followed by H\"older's inequality on
the probability space $(\sphere,\surf)$ gives
$\SW_q(\mu,\nu)\le\SW_r(\mu,\nu)$.

\smallskip\noindent\emph{The endpoint below order two.}
For $1<p<2$, Theorem~\ref{thm:small} gives admissibility of
$p/(2p+d-2)$. For the measures of Theorem~\ref{thm:planar-waves},
order monotonicity and admissibility of $\alpha$ give
\[
 n^{-1}\lesssim W_1(\mu_n,\nu_n)\le W_p(\mu_n,\nu_n)
 \lesssim \SW_p(\mu_n,\nu_n)^\alpha
 \lesssim n^{-\alpha(2+(d-2)/p)} .
\]
Letting $n\to\infty$ forces $\alpha\le p/(2p+d-2)$.

\smallskip\noindent\emph{The critical power for $2\le p\le\crit$.}
Order monotonicity and Theorem~\ref{thm:critical} give
\[
 W_p(\mu,\nu)^\crit\le W_\crit(\mu,\nu)^\crit
 \le C_d\,\SW_2(\mu,\nu)\le C_d\,\SW_p(\mu,\nu).
\]
Thus $1/\crit=2/(d+2)$ is admissible. In each direction the coupling
provided by Theorem~\ref{thm:all-directions} has displacements bounded
by $C_d h^\crit$, so $\SW_p(\mu_h,\nu_h)\le C_d h^\crit$.
The ambient lower bound from the same theorem gives
$W_p(\mu_h,\nu_h)\ge W_1(\mu_h,\nu_h)\ge c_d h$.
Admissibility forces $h\lesssim h^{\crit\alpha}$ for all sufficiently
small $h>0$, hence $\alpha\le 1/\crit$.

\smallskip\noindent\emph{The power $1/p$ above the critical order.}
For $p>\crit$, the diameter bound on $\Ball_1$ gives
$|x-y|^p\le 2^{p-\crit}|x-y|^\crit$ for every pair of support points.
Taking infima over couplings and using Theorem~\ref{thm:critical} gives
\[
 W_p(\mu,\nu)^p\le 2^{p-\crit}W_\crit(\mu,\nu)^\crit
 \le 2^{p-\crit}C_d\,\SW_p(\mu,\nu).
\]
This proves admissibility of $1/p$. Conversely,
Proposition~\ref{prop:rare-mass} gives
$t^{1/p}/4\le C_{d,p,\alpha}(C_dt)^\alpha$ for $0<t\le1/2$.
Letting $t\downarrow0$ forces $\alpha\le1/p$.

The planar oscillations below $2$, the directional couplings on
$[2,\crit]$, and the moving atom above $\crit$ therefore give matching
upper bounds in the three ranges. Let $a$ be the endpoint obtained for
the given $(d,p)$. All projections are supported on $[-1,1]$, so
$\SW_p(\mu,\nu)\le 2$. For every $0<\eta<a$ we have
\[
 \SW_p(\mu,\nu)^a\le 2^{a-\eta}\SW_p(\mu,\nu)^\eta .
\]
The estimate at $a$ thus gives the full interval $(0,a]$.
\end{proof}

\enlargethispage{3\baselineskip}


\begin{thebibliography}{CFMW25}

\bibitem[BG]{bobkov2024} S.~G. Bobkov and F.~G\"otze, \emph{Quantified Cram\'er--Wold continuity theorem for the Kantorovitch transport distance}, \href{https://afst.centre-mersenne.org/page/articles-a-paraitre/}{Ann. Fac. Sci. Toulouse Math. (6), to appear}.

\bibitem[BB26]{bolbotowski2026} K.~Bo{\l}botowski and G.~Bouchitt\'e, \href{https://doi.org/10.1007/s00440-026-01527-4}{\emph{Sharp inequalities between Zolotarev and Wasserstein distances in $\mathcal{P}_2(\RR^d)$}}, Probab. Theory Related Fields \textbf{196} (2026), 3139--3155.

\bibitem[Bon13]{bonnotte2013} N.~Bonnotte, \href{https://tesidottorato.depositolegale.it/handle/20.500.14242/124305}{\emph{Unidimensional and evolution methods for optimal transportation}}, doctoral thesis, Universit\'e Paris-Sud and Scuola Normale Superiore, Pisa, 2013.

\bibitem[CFMW25]{carlier2025} G.~Carlier, A.~Figalli, Q.~M\'erigot and Y.~Wang, \emph{Sharp comparisons between sliced and standard $1$-Wasserstein distances}, preprint, \href{https://arxiv.org/abs/2510.16465v1}{arXiv:2510.16465v1}, 2025.

\bibitem[FG15]{fournier2015} N.~Fournier and A.~Guillin, \href{https://doi.org/10.1007/s00440-014-0583-7}{\emph{On the rate of convergence in Wasserstein distance of the empirical measure}}, Probab. Theory Related Fields \textbf{162} (2015), 707--738.

\bibitem[Hop26]{hopper2024} J.~S. Hopper, \emph{Sliced Wasserstein geodesics and equivalence of metrics}, preprint, \href{https://arxiv.org/abs/2407.07219v2}{arXiv:2407.07219v2}, 2026.

\bibitem[KT26]{kitagawa2026} J.~Kitagawa and A.~Takatsu, \href{https://doi.org/10.1512/iumj.2026.75.60788}{\emph{Sliced optimal transport: Is it a suitable replacement?}}, Indiana Univ. Math. J. \textbf{75} (2026), no.~2, 487--524.

\bibitem[LM26]{letrouit2026} C.~Letrouit and Q.~M\'erigot, \emph{Embedding large subsets of Wasserstein spaces into Banach spaces}, preprint, \href{https://arxiv.org/abs/2610.12029v1}{arXiv:2610.12029v1}, 2026.

\bibitem[NS26]{nilesweed2026} J.~Niles-Weed and J.~Shkrob, \emph{Nearly sharp comparison results for sliced and max-sliced Wasserstein distances}, preprint, \href{https://arxiv.org/abs/2608.13374v1}{arXiv:2608.13374v1}, 2026.

\bibitem[PS25]{park2025} S.~Park and D.~Slep\v cev, \href{https://doi.org/10.1016/j.jfa.2025.110975}{\emph{Geometry and analytic properties of the sliced Wasserstein space}}, J. Funct. Anal. \textbf{289} (2025), no.~7, article~110975.

\bibitem[RPDB12]{rabin2012} J.~Rabin, G.~Peyr\'e, J.~Delon and M.~Bernot, \href{https://doi.org/10.1007/978-3-642-24785-9_37}{\emph{Wasserstein barycenter and its application to texture mixing}}, in \emph{Scale Space and Variational Methods in Computer Vision}, Lecture Notes in Comput. Sci., vol.~6667, Springer, Berlin, 2012, 435--446.

\bibitem[Ste70]{stein1970} E.~M. Stein, \href{https://www.jstor.org/stable/j.ctt1bpmb07}{\emph{Singular integrals and differentiability properties of functions}}, Princeton Mathematical Series, vol.~30, Princeton University Press, Princeton, NJ, 1970.

\bibitem[Vil03]{villani2003} C.~Villani, \href{https://doi.org/10.1090/gsm/058}{\emph{Topics in optimal transportation}}, Graduate Studies in Mathematics, vol.~58, American Mathematical Society, Providence, RI, 2003.

\end{thebibliography}
\end{document}